%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={When can an asset re-enter an optimal portfolio?},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91G10, 90C33, 15B48},
  pdfkeywords={portfolio selection, parametric complementarity, inverse M-matrices}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[When can an asset re-enter an optimal portfolio?]{When can an asset re-enter an optimal portfolio?}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 23, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $7$ of $7$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/when-can-an-asset-re-enter-an-optimal-portfolio}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For a long-only portfolio, when can an asset leave and later return as the weight $t>0$ on expected return increases? Fix a rational symmetric positive definite matrix $C$ on $n\ge2$ assets. Use covariance $DCD$ with positive rational diagonal scales and pairwise distinct rational returns. Every asset's holding set is an interval, possibly empty, for all such data exactly when each connected covariance block is nonnegative with nonpositive inverse off-diagonals or has nonpositive off-diagonals. Monotonicity already gives the latter case. Under this test, for each fixed $D$ the maximum number of distinct supports persisting on open intervals is $2n-|T|$, where $T$ consists of the assets tied in marginal variance with the holdings at minimum variance. Lean checks the theorems, the corollary, the supporting propositions and both examples. Companion page and archive: \url{https://mathdiscoveries.org/results/when-can-an-asset-re-enter-an-optimal-portfolio}.
\end{abstract}

\maketitle

\section{Which assets can come back?}
The highest-return asset can disappear, but it must eventually
return. Indeed the return gain per unit moved to it from any rival
grows at least as fast as $t$ times the smallest return gap, while
marginal risk differences stay bounded on the simplex.
We ask which covariance matrices rule out a gap uniformly in scales
and returns. First, we remove the budget constraint and analyze each
component along a common line. Second, we construct a gap by eliminating
a principal block. Finally, we count endpoints and show how to separate
them. The count is restricted to matrices passing the test. A failing
matrix may still have interval holdings on particular paths.

Fix $n\ge 2$ and a rational symmetric positive definite matrix $C$.
Let $D$ be diagonal with positive rational entries and let $\mu$ have
pairwise distinct rational entries. Write $Q=DCD$. For real $t\ge0$
let $w(t)$ maximize
\[
 t\mu^\top w-\tfrac12 w^\top Qw,\qquad
 w\ge0,\quad {\bf1}^\top w=1 .
\]
\begin{proposition}[Unique portfolio]\label{prop:unique}
For every such tilt there is a unique optimizer, even if returns tie.
\end{proposition}
The simplex is compact and nonempty, and the objective is strictly
concave, proving the proposition.
Write $P(t)=\{i:w_i(t)>0\}$. Let $L$ count distinct sets $P(t)$
constant on a nonempty open interval of positive $t$. A set seen only
at a breakpoint contributes nothing.

Join distinct indices when $C_{ij}\ne0$. For each connected component
$K$ use the principal block $C_K$. Call it A if $C_K$ is entrywise
nonnegative and $C_K^{-1}$ has nonpositive off-diagonal entries.
Call it B if it has at least two indices and $C_K$ has nonpositive
off-diagonal entries. Singletons are A. Let $c_A$ count A components
and $n_B$ count individual assets in B components.

\begin{theorem}[Interval holdings]\label{thm:blocks}
For fixed $C$, the set $\{t>0:i\in P(t)\}$ is an interval, possibly
empty, for every $D,\mu$ as above and every $i$ if and only if each
component is A or B.
\end{theorem}

\begin{theorem}[A gap of positive length]\label{thm:gap}
If the test fails, some such data give an asset
held throughout two open intervals separated by an open interval of
zero weight, all of positive length in $t>0$.
\end{theorem}

Fix $D$. Put $v=w(0)$ and define
\[
 T=\{i:(Qv)_i=v^\top Qv\}.
\]
\begin{proposition}[Ties at minimum variance]\label{prop:marginal}
All held assets lie in $T$. Membership is equivalent to agreement
of marginal variance with every held asset.
\end{proposition}
Moving mass between held assets shows that their marginals $(Qv)_i$
are equal. Their weighted mean is $v^\top Qv$, so $T$ contains every
held asset and precisely those assets whose marginal equals that of
every held asset. This argument needs no block condition.

\begin{theorem}[Fixed scales]\label{thm:fixed}
If every component is A or B, then for every fixed $D$
the maximum of $L$ over pairwise distinct rational returns
is $2n-|T|$.
\end{theorem}

\begin{theorem}[Possible ties]\label{thm:ties}
If every component is A or B, then as the positive rational scales vary,
$T$ ranges over exactly the sets containing all B assets and meeting
each A component.
\end{theorem}

\begin{theorem}[Variable scales]\label{thm:counts}
If every component is A or B, then $\max_{D,\mu} L=2n-c_A-n_B$
over the stated data.
\end{theorem}

\subsection{Relation to earlier results}
The diagonal case is known. For positive variances and distinct returns,
Theorem 3.1 of Best and Hlouskova~\cite{bh} gives the whole path. Assets
leave in increasing order of return, none returns, and there are $n$
supports. Here $|T|=n$, so our $2n-|T|$ is also $n$. We know this theorem
and its exact hypotheses only through Xu~\cite[Corollary 5.1, p.~47]{xu},
which states that the corollary is precisely that theorem.
Xu~\cite[Theorem 3.1]{xu} also finds $n$ intervals without re-entry for
some covariances whose correlations lie in one row and column, under
joint conditions on covariance and returns.

For weakly correlated assets the abstract of Best and Zhang~\cite{bz}
states that assets fall to zero and stay there, and that the number of
parametric intervals equals the number of assets.
Entry size relative to a diagonal can change with scale. Positive
constant correlation, and a single-index covariance whose loadings all
have one sign, give A by inversion of a diagonal plus a rank-one matrix,
so the frontier criteria of Elton, Gruber and Padberg~\cite{egp} may
overlap these special cases. See also Pang's
pivoting approach~\cite{pang}. We have not read \cite{egp,pang,bh,bz} in full.
We know \cite{pang,bz} from their abstracts, \cite{bh} from its
abstract and Xu's essay, and \cite{egp} only from its bibliographic
record and a search summary.

For monotonicity we rely on the monograph account of Cottle~\cite{cottle}. This gives B sufficiency.
Indeed, for a P-matrix and a fixed positive direction, Proposition
4.8.6 of Cottle, Pang and Stone~\cite{cps} gives antitonicity for
every intercept when every principal inverse sends the restricted
direction to a nonnegative vector. Below their parameter is $-u$.
Megiddo~\cite{megiddo} restates two theorems of Cottle and extends
them to a broader class of matrices. For $t>0$ let $\tau$ be the
number with $Qw-t\mu+t\tau\mathbf{1}\ge0$ and equality on the support.
It is $-u$ below and increases with $t$. Adding a constant to all
returns adds it to $\tau$ and leaves $w$ unchanged. Where $\tau>0$,
the two theorems say that $w/(t\tau)$ is nonincreasing in $t$ for all
returns exactly when $Q_S^{-1}\mathbf{1}_S\ge0$ for every nonempty index
set $S$, and that this holds at every scale exactly when the
off-diagonal entries of $C$ are nonpositive.
We know Kaneko~\cite{kaneko}, also on monotone
solutions, only from a summary of its abstract.

Later work contains the same case. The vector $x=w/t$ minimizes
$-\mu^\top x+\frac12x^\top Qx+\tau\mathbf{1}^\top x$ over $x\ge0$.
Suppose that $Q_S^{-1}\mathbf{1}_S>0$ for every nonempty index set $S$.
Then the algorithm of G\'omez, He and Pang~\cite{ghp} follows this path
over all $\tau\ge0$, and an asset that reaches zero stays there as $t$
grows. A shift of the returns moves all breakpoints to $\tau>0$, so
this covers every $t>0$. Pang and Han~\cite{ph} use the same algorithm
under the weak inequality. He et al.~\cite{he} state the result
of~\cite{ghp} for Stieltjes matrices. The hypothesis holds on a B block
at every scale. It holds on some A blocks at special scales, for
example at constant positive correlation and equal variances. When it
holds for all of $Q$, there are at most $n$ supports.

Gonz\'alez-Sanz, Nutz and Riveros Valdevenito~\cite{gnr} characterize
the polytopes on which a quadratically regularized linear program has
monotone support. In the norm given by $Q$ their conditions on the
simplex are $Q^{-1}\mathbf{1}>0$ and $Q_S^{-1}\mathbf{1}_S\ge0$ for every
nonempty $S$. Monotone there means that an asset outside the support
never enters later. This excludes re-entry, but it is a stronger
property, since here an asset may be absent at first and enter once.
Every A block with at least two assets violates these conditions at some
scales. For identity covariance, Gupta, Mortagy and
Pokutta~\cite{gmp} also obtain nested supports and a linear bound
on the breakpoints.

These results do not give A sufficiency at every scale, the converse
for re-entry, or the maximum of $L$ when $T$ omits an asset. On a
positive pair an inverse row can have negative product with a positive
direction. Our A argument instead controls the sign of a concave
function. Worst cases for support vector machines
and signed lasso paths~\cite{gjm,my} involve different feasible sets.

Schmelzer and Hastie~\cite{curve} relate a unique fully invested
solution with Gram data and feasible nonnegative box bounds to a
reciprocal budget with rescaled bounds. Schmelzer reports numerical
re-entry~\cite{solver} and treats general critical lines~\cite{cvx}.
Here the issue is a universal exclusion test. One-factor studies
\cite{ks,gks} also consider the minimum-variance endpoint. We need
even the assets tied at zero there.

\section{Removing the budget constraint}

For $q\in\mathbb R^n$ let $x(q)$ minimize
$\frac12 x^\top Cx-q^\top x$ over $x\ge0$. Positive definiteness gives existence
by coercivity and uniqueness by strict convexity. Write $y(q)=Cx(q)$.
The optimality conditions are
\[
 x\ge0,\quad y\ge q,\quad x_i(y_i-q_i)=0\quad(1\le i\le n).
 \tag{1}
\]
Indeed one-sided coordinate variations give necessity, and the first-order
inequality against every feasible vector gives sufficiency. Solutions are
positively homogeneous in $q$. They are also continuous. Adding the
first-order inequalities for $q,q'$, with each solution as the other's
competitor, gives, with $\Delta x=x(q')-x(q)$,
\[
 (\Delta x)^\top C\Delta x\le(q'-q)^\top \Delta x .
 \tag{2}
\]
The smallest eigenvalue of $C$ is positive, so this implies a Lipschitz
bound.

Put $b=D^{-1}\mathbf{1}>0,\ a=D^{-1}\mu$, and $q(u)=a+ub$.
Conversely, any rational $b>0,a$ with distinct ratios $a_i/b_i$
gives allowed data by $D_{ii}=1/b_i,\ \mu_i=a_i/b_i$.
Use $x(u),y(u)$ as shorthand along this line. The zero solution occurs
exactly for $u\le u_*=-\max_i\mu_i$. For $u>u_*$, set
\[
 m(u)=b^\top  x(u),\quad t=1/m(u),\quad w=tD^{-1}x(u).
 \tag{3}
\]
Here $m>0$, the weights sum to one, and
\[
 Qw-t\mu-tu\mathbf{1}=tD(y(u)-q(u))\ge0
\]
with equality on the support. These conditions certify the unique simplex
optimizer by the first-order inequality. For $u'>u>u_*$, the solutions
cannot agree, since any common positive coordinate would require equal
values of $q_i$ at the two parameters. Thus (2) gives $m(u')>m(u)$.
At $u_*$ the mass tends to zero by continuity. As $u\to\infty$,
$x(u)/u=x(b+a/u)\to x(b)\ne0$, so $m(u)\to\infty$.
Consequently (3) is a decreasing homeomorphism of the two parameter
intervals, preserving supports and reversing their order.

At the minimum-variance endpoint let $m_b=b^\top x(b)>0$. Directly,
\[
 v=D^{-1}x(b)/m_b,\quad Qv=Dy(b)/m_b,\quad v^\top Qv=1/m_b.
 \tag{4}
\]
In fact the right-hand candidate for $v$ is feasible and $Qv\ge
\mathbf{1}/m_b$ with equality on its support, proving optimality at $t=0$
and the last identity. Hence $T(C,D)=\{i:y_i(b)=b_i\}$.

For later use, the parameters with a specified nonempty support $S$ are
given exactly by
\[
 x_S=C_S^{-1}q_S>0,\quad x_{S^c}=0,\quad C_{S^c S}x_S-q_{S^c}\ge0 .
 \tag{5}
\]
These are affine inequalities on the line. Each support thus occurs on an
interval, possibly a point or the empty set, even for an arbitrary positive
definite $C$. This statement concerns the entire support, whereas one
asset can occur in many different supports. There are finitely many pieces,
and strict positivity of all inactive gaps in (5) makes a support stable
under small changes of $q$.

\section{Why both types work}

Equation (1) separates over the components with the same scalar $u$.
We use the following elementary matrix fact. If $M$ is symmetric positive
definite with nonpositive off-diagonals, every principal submatrix has an
entrywise nonnegative inverse with strictly positive diagonal. Moreover,
$M^{-1}$ is strictly positive entrywise if the graph of $M$ is connected.
To see this take $s$ larger than the largest eigenvalue and write
$M=sI-N$. Then $N\ge0$ entrywise with spectral radius less than $s$, so
$M^{-1}=\sum_{k\ge0}N^k/s^{k+1}$. The identity gives the diagonal and
paths give the strict entries in the connected case. The same argument
works on each principal submatrix.

On a B block, (5) gives active slopes $C_S^{-1}b_S>0$, using $S$
locally in the block. Inactive coordinates are zero. Continuity and the
finite partition into affine pieces imply that every coordinate is
nondecreasing over the whole line. Also $x(b)_K=C_K^{-1}b_K>0$ on this
block $K$, so all its vertices belong to $T$.

On an A block $K$, suppress the block indices and put $M=C_K^{-1}$.
The vector $y(q)$ is the coordinatewise least vector satisfying
\[
 z\ge q,\quad Mz\ge0 .
 \tag{6}
\]
It satisfies (6) itself. For any other feasible $z$, let
$I=\{i:y_i>z_i\}$. If nonempty, then $y_I>q_I$ and $(My)_I=0$
by (1). Since $M_{I I^c}\le0$ and $(y-z)_{I^c}\le0$,
\[
 M_{II}(y-z)_I\le (M(y-z))_I\le0.
\]
Multiplication by the nonnegative inverse contradicts positivity on $I$.
This proves leastness. The sum of two feasible vectors is feasible for the
sum of their right-hand sides, so $y(q+q')\le y(q)+y(q')$.
Together with positive homogeneity this gives convexity of each $y_i$.

Define
\[
 g_i(q)=M_{ii}q_i+\sum_{j\ne i}M_{ij}y_j(q).
\]
It is concave, positively homogeneous and superadditive by the signs just
proved. Furthermore
\[
 x_i(q)=\max\{0,g_i(q)\}.
 \tag{7}
\]
Indeed $g_i=x_i-M_{ii}(y_i-q_i)$, and (1) gives the identity in both
cases $x_i>0$ and $x_i=0$. Thus $x_i(u)>0$ is a strict superlevel
condition for a concave function of $u$, giving an interval or the empty
set. If $i\in T$, then $g_i(b)=x_i(b)\ge0$. For every $h>0$,
\[
 g_i(q(u+h))\ge g_i(q(u))+h g_i(b)\ge g_i(q(u)).
\]
Such a coordinate can never leave after entering, including when it ties at
zero weight in (4). For $i\notin T$, continuity and homogeneity give
$(y_i(u)-q_i(u))/u\to y_i(b)-b_i>0$, so it is absent for all large $u$.
This proves sufficiency and identifies which exits can occur.

\section{Constructing re-entry}

First, find two vertices $i,j$ and a nonempty set $S$ disjoint from
them. With $P=(i,j)$, we require
\[
 H=C_{PP}-C_{PS}C_S^{-1}C_{SP}
   =\begin{pmatrix}\alpha&-\gamma\\-\gamma&\beta\end{pmatrix}.
 \tag{8}
\]
We also require $\gamma>0$ and a positive entry in $C_{iS}C_S^{-1}$. Here $H$ is positive definite by eliminating the $S$ variables from the
quadratic form on $S\cup P$, so $\alpha,\beta>0$ and
$\alpha\beta>\gamma^2$.

\paragraph{Both signs.} Connectivity gives two incident edges of
opposite sign by walking from a positive edge to a negative one. Name them
$C_{ik}=p>0$ and $C_{ij}=-r<0$, and put $s=C_{kj}$.
Eliminating $k$ gives off-diagonal $-r-ps/C_{kk}$. If it is negative,
use $S=\{k\}$. Otherwise $s\le-rC_{kk}/p$, and eliminating $i$ gives
\[
 s+pr/C_{ii}\le -rC_{kk}/p+pr/C_{ii}<0
\]
by $p^2<C_{ii}C_{kk}$. Interchange $i,k$ in this second case.
In either orientation the regression coefficient on the eliminated vertex
is positive.

\paragraph{A nonnegative block.} Some pair $i,j$ has
$(C_K^{-1})_{ij}>0$. A two-by-two nonnegative positive definite block
has nonpositive inverse off-diagonal, so $S=K\setminus\{i,j\}$ is
nonempty. By block elimination
$(C_K^{-1})_{PP}=H^{-1}$ (solve with right-hand side zero on $S$).
Inverting a positive definite two-by-two matrix reverses its off-diagonal
sign, giving $H_{ij}<0$. Thus $C_{iS}\ne0$,
since $C_{ij}\ge0$. The scalar $C_{iS}C_S^{-1}C_{Si}$ is strictly
positive and $C_{Si}\ge0$, so the row $C_{iS}C_S^{-1}$ has a positive entry.
These two cases exhaust the excluded components.

\paragraph{Opening a gap.} Second, choose positive rational
$b_S$ with $p_i=C_{iS}C_S^{-1}b_S>0$, for instance by making one
coordinate at a positive coefficient sufficiently large. Write
$p_j=C_{jS}C_S^{-1}b_S$. Choose rational $0<d<p_i$, set
$b_i=p_i-d$, and choose rational $e>\max\{-p_j,\beta d/\gamma\}$,
setting $b_j=p_j+e$. Use $b_\ell=1$ on the remaining set
$R=(S\cup P)^c$. Fix a positive rational vector $z$ on $S$ and start
with
\[
 a_S=C_S z,\quad a_P=C_{PS}z,\quad
 a_R=C_{RS}z-\mathbf{1} .
\]
At $u=0$, $x_S=z$, all other weights in (1) vanish, and the gaps on
$R$ equal one. Hence for all sufficiently small $|u|$ the coordinates
on $S$ remain positive and those on $R$ stay inactive. Solve the
equalities on $S$ to obtain
\[
 x_S=z+C_S^{-1}(ub_S-C_{SP}x_P),\quad
 (y-q)_P=Hx_P-u(-d,e)^\top .
\]
For $u<0$ close to zero, take $x_i=-ud/\alpha>0,\ x_j=0$.
The gap at $j$ is $(-u)(e-\gamma d/\alpha)>0$, since
$\beta/\gamma>\gamma/\alpha$. For $u>0$ close to zero both are positive,
as
\[
 x_P=uH^{-1}(-d,e)^\top 
   =\frac{u}{\alpha\beta-\gamma^2}
     (\gamma e-\beta d,\ \alpha e-\gamma d)^\top >0 .
\]
These are the unique solutions of the reduced conditions (1).

Finally, fix a sufficiently small rational $\eta>0$ so these two supports have
strict inactive gaps at $-\eta,\eta$. Decrease both $a_i,a_j$ by the
same sufficiently small positive rational number. The two outer supports
persist by (5), and at zero $S$ alone is active with every inactive gap
strictly positive. The three support conditions now hold on an open
neighborhood of the new intercept vector. Pick a rational intercept in
that neighborhood off the finitely many hyperplanes
$a_k b_\ell=a_\ell b_k$ for $k\ne\ell$. This is possible since their
complement is open dense and rational vectors are dense. All three
parameters have positive mass since $S\ne\varnothing$. Their supports
persist on neighborhoods in $u$, and (3) gives the required open
intervals of presence, absence and presence for asset $i$.
This proves necessity with all rationality and distinctness conditions.

\section{Counting entries and exits}

Assume all components are allowed and fix $b>0$ rational. Traverse $u$
from the empty support on the left. Each asset enters at most once, and
only indices outside $T$ can exit. A nonempty positivity interval has
one finite left endpoint and at most one finite right endpoint. There are
at most $n+(n-|T|)$ distinct finite endpoints. Between them the support
is constant, and the initial empty interval is excluded. Even coincident
endpoints or supports present only at a point cannot increase this bound.
Thus $L\le 2n-|T|$.

For equality we make two choices. First, choose $a$ in the nonempty open set
$\{a:C^{-1}a>0\}$. This makes the support full at $u=0$. Second, require that at every parameter at most one index have both zero weight
and zero gap in (1). For each $S$ and distinct $i,j\notin S$,
the equations
\[
 q_i=C_{iS}C_S^{-1}q_S,\quad q_j=C_{jS}C_S^{-1}q_S
\]
define a linear subspace $V$ of codimension two, since the two left
coordinates are independent. For $S=\varnothing$ the right sides are
zero. Any line $a+\mathbb R b$ meeting $V$ requires
$a\in V+\mathbb R b$, a proper subspace. Exclude all finitely many such
subspaces, along with the ratio ties. A rational $a$ remains by openness
and density. Applying this exclusion to the actual support proves the
requirement.

Every finite endpoint of an asset's positive interval has zero weight by
continuity and zero gap by approach through positive weights. Hence all
endpoints are distinct. Every asset enters by $u=0$. Precisely the $n-|T|$ indices outside $T$ exit, by the sufficiency argument.
Each endpoint therefore changes the support, and no open piece repeats an
earlier support by (5). From the first entry onward this gives exactly
$2n-|T|$ nonempty open pieces with distinct supports.

Finally, every A component has at least one index in $T$, since (1) on
that block at $q=b>0$ cannot have the zero solution. Every B vertex is
in $T$. To realize any permitted set, work on each A block $K$. Its
inverse $M$ has connected graph, since a disconnected graph would make
$M$ and hence $C_K$ block diagonal after permutation. Thus $C_K$
is strictly positive entrywise by the matrix fact above. For the
desired nonempty subset $U\subseteq K$, put $h=\mathbf{1}_U$ on $K$
and $f=C_K h>0$. Set $b_i=f_i$ on $U$ and $b_i=f_i/2$ elsewhere
in the block. Then $x(b)_K=h$ satisfies (1) with equality $y_i(b)=b_i$
exactly on $U$. Use $b_i=1$ on B blocks. This rational choice realizes
the desired set. Taking one vertex per A block gives the minimum
$|T|=c_A+n_B$, proving the claimed maximum for each fixed $C$.

\subsection{A zero weight that changes the answer}
Take independent blocks of sizes $3,2,1,2$, with unit diagonal.
The first has upper triangle $(1/2,1/6,1/3)$. The pair covariances
are $-1/2$ and $1/4$ in order. The first block is A by elimination
(the middle variable screens the outer pair), so the types are
A, B, A, A. Take
\[
 b=(1,z,1/12,1,1,1,1,1/8)^\top,\quad
 a=C(1,2,3,4,5,6,7,8)^\top.
\]
Recover $D,\mu$ as in (3) and the paragraph preceding it.
For $z=1/4$ and $z=1/2$ the minimum-variance support is
$\{1,4,5,6,7\}$. Indeed on the first block $x(b)=(1,0,0)^\top$
and the second coordinate of $y(b)$ is $1/2$. The last block similarly gives
$(1,0)^\top$. Thus only the second asset changes tie status.
The maxima fall from $\val{strictCount}$ to $\val{tieCount}$.
Exact enumeration attains both. For each nonempty $S$, put
$B=Q_S^{-1}$ and solve
\[
 w_S=B(t\mu_S+\lambda\mathbf{1}),\qquad
 \lambda=\frac{1-t\mathbf{1}^\top B\mu_S}
 {\mathbf{1}^\top B\mathbf{1}} .
\]
Intersect $t>0$ with strict active positivity and the weak inactive
conditions $Q_{iS}w_S\ge t\mu_i+\lambda$. Retain intervals of
positive length. This calculation illustrates the theorem and is
independent of the mass parametrization.

\section{Why small blocks can miss re-entry}

\begin{theorem}[Exceptional pair]\label{thm:family}
For each integer $m\ge1$ let $f_k=k/(2(k+1))$ for integer $k\ge0$.
Take unit diagonal on $m+2$ assets and set all off-diagonal entries
to $1/2$ except $C_{12}=C_{21}=(f_{m-1}+f_m)/2$. The matrix is
positive definite and every nonempty proper principal block is A.
Yet some positive rational scales and pairwise distinct rational
returns give re-entry on open intervals. \end{theorem}
\begin{corollary}[No fixed size suffices]\label{cor:size}
For every natural $k$
even A on all nonempty principal blocks of size at most $k$ cannot
guarantee interval holdings for all positive rational scales and
pairwise distinct rational returns on rational positive definite
matrices of order at least two.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:family} and Corollary~\ref{cor:size}]
Write $p=(f_{m-1}+f_m)/2$.
A submatrix omitting at least one of the first two indices is of the
form $(I+J)/2$, where $J$ denotes the all-ones matrix of the appropriate
size. In size $k$ its inverse is $2(I-J/(k+1))$, giving type A.

For a submatrix containing the pair and $k$ further indices, eliminating
the latter subtracts $f_k J$ from the two-by-two pair block, since each
cross entry is $1/2$. The resulting matrix has eigenvalues $1-p$
and $1+p-2f_k$, both positive for $0\le k\le m$. This proves positive
definiteness by completing the square, including for the full matrix.
The inverse entry for the pair has the sign of $f_k-p$, positive at
$k=m$ and negative for $k<m$.

For $k>0$, the cross block of the inverse is the negative of the product
of the inverse reduced pair block, the original cross block, and
$2(I-J/(k+1))$. It is strictly negative because the two outside factors
send their respective all-ones vectors to positive multiples of themselves.
The remaining principal block of the inverse is the inverse of
\[
 (I+J)/2-\frac{1}{2(1+p)}J
   = I/2+\frac{p}{2(1+p)}J ,
\]
by eliminating the pair first. Its off-diagonals are nonpositive by
$(aI+dJ)^{-1}=I/a-dJ/[a(a+kd)]$ for $a>0,d\ge0$.
Thus all proper submatrices pass, and the converse applies to the full matrix.
Taking $m$ arbitrarily large rules out any test requiring only that all
principal submatrices up to a fixed size pass the interval criterion.

\end{proof}
\section{Two paths with re-entry}
\begin{proposition}[Three assets]\label{prop:examples}
Take unit diagonal and the upper triangle
$(C_{12},C_{13},C_{23})=(1/2,-1/4,0)$,
$D=\operatorname{diag}(5/2,1,1)$ and
$\mu=(49/40,1,0)^\top$. On the open intervals of $t>0$
cut by $15/17, 1, 10/9, 200/9$ the supports in order are
\[
 \{1,2,3\},\quad\{2,3\},\quad\{2\},\quad\{1,2\},\quad\{1\}.
\]
The data have positive definite covariance, positive scales,
distinct returns and a single component of neither type.
\end{proposition}
\begin{proposition}[Four assets]\label{prop:four}
For four assets use unit diagonal, covariance $1/4$ within the
pairs $\{1,2\},\{3,4\}$ and $2/5$ across. Put
\[
\begin{aligned}
 D&=\operatorname{diag}(1000/639,1/2,1,1),\\
 \mu&=D(r,r,3/2,9/4)^\top,\quad r=119999/100000 .
\end{aligned}
\]
Every triple passes A. In neighborhoods of the increasing times
\[
 \frac{615000000}{2096287211},\quad\frac{1}{3},\quad
 \frac{24800000}{70431997}
\]
the supports are respectively $\{1,2,3,4\},\{3,4\},\{1,3,4\}$.
These data have positive definite covariance, positive scales,
distinct returns and a single component of neither type.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:examples} and~\ref{prop:four}]
The three-asset leading minors are $1,3/4, \frac{11}{16}$ and the signs
are mixed. Use (1) with $a=(49/100,1,0)^\top$,
$b=(2/5,1,1)^\top$. The knots in increasing $u$ are
\[
\begin{array}{c|ccc}
u & x_1&x_2&x_3\\\hline
-49/40 &0&0&0\\
-151/160&9/80&0&0\\
-1/10&0&9/10&0\\
0&0&1&0\\
1/15&0&16/15&1/15
\end{array}
\]
Multiplication gives the successive nonzero gaps on indices
$\{2,3\},\{3\},\{3\},\{1\},\varnothing$, with all other gaps
zero. Linear interpolation preserves complementarity since for
each index either weight or gap vanishes at both ends. Extend the last
row with slope $(12,49,58)^\top/55$, which $C$ maps to $b$.
Equation (3) reverses the order and gives the stated cuts.

In the second example the two pair differences have eigenvalue $3/4$.
On pair constants the eigenvalues are $5/4\pm4/5$. In a triple the
reduced off-diagonal is either $1/4-(2/5)^2$ or $2/5-(1/4)(2/5)$,
both positive. In the full matrix eliminating the last pair leaves
off-diagonal $-3/500$, so the inverse fails the sign test. The
returns satisfy $\mu_2<\mu_3<\mu_1<\mu_4$.
For a direct certificate take $u=1/10, 0, -1/10$ in order.
With $b=(639/1000,2,1,1)^\top$, substitution in (5) gives
the respective vectors
\[
\begin{aligned}
 &(2447,337253,1883896,3728896)^\top/1845000,\\
 &(0,0,1,2)^\top,\\
 &(\val{firstNumerator},0,1140752,2380752)^\top/1240000 .
\end{aligned}
\]
The middle inactive gaps both equal $1/100000$, and the last gap
at the second index is $337303/2480000$. All displayed active
coordinates are strictly positive. Thus (3) and strict stability
give the claimed neighborhoods.
\end{proof}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Covariance\penalty5000{}Blocks\penalty5000{}Portfolio\penalty5000{}Reentry} ($200$ audited declarations in the sealed snapshot, plus $19$ generated lemmas) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $11$ of $11$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 11/11 exact (automated check only). Witnesses (CovarianceBlocksPortfolioReentry/axioms.out): 8 of 8 binder-inhabitation checks and 2 standalone sanity checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($27$ definitions ($23$ core + $4$ supporting), $11$ theorem signatures), $8$ of $8$ binder-inhabitation checks and $2$ standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/when-can-an-asset-re-enter-an-optimal-portfolio}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Proposition~\ref{prop:unique}: Unique portfolio & Lean Kernel & \texttt{Covariance\allowbreak{}Blocks\allowbreak{}Portfolio\allowbreak{}Reentry.\allowbreak{}exists\allowbreak{}Unique\_\allowbreak{}is\allowbreak{}Optimal} \\
Theorem~\ref{thm:blocks}: Interval holdings & Lean Kernel & \texttt{Covariance\allowbreak{}Blocks\allowbreak{}Portfolio\allowbreak{}Reentry.\allowbreak{}no\_\allowbreak{}reentry\_\allowbreak{}iff\_\allowbreak{}blocks} \\
Theorem~\ref{thm:gap}: A gap of positive length & Lean Kernel & \texttt{Covariance\allowbreak{}Blocks\allowbreak{}Portfolio\allowbreak{}Reentry.\allowbreak{}exists\_\allowbreak{}reentry\_\allowbreak{}of\_\allowbreak{}not\_\allowbreak{}blocks} \\
Proposition~\ref{prop:marginal}: Ties at minimum variance & Lean Kernel & \texttt{Covariance\allowbreak{}Blocks\allowbreak{}Portfolio\allowbreak{}Reentry.\allowbreak{}mem\_\allowbreak{}tie\allowbreak{}Set\_\allowbreak{}iff} \\
Theorem~\ref{thm:fixed}: Fixed scales & Lean Kernel & \texttt{Covariance\allowbreak{}Blocks\allowbreak{}Portfolio\allowbreak{}Reentry.\allowbreak{}is\allowbreak{}Greatest\_\allowbreak{}held\allowbreak{}Set\allowbreak{}Count\_\allowbreak{}fixed\_\allowbreak{}scale} \\
Theorem~\ref{thm:ties}: Possible ties & Lean Kernel & \texttt{Covariance\allowbreak{}Blocks\allowbreak{}Portfolio\allowbreak{}Reentry.\allowbreak{}exists\_\allowbreak{}tie\allowbreak{}Set\_\allowbreak{}eq\_\allowbreak{}iff} \\
Theorem~\ref{thm:counts}: Variable scales & Lean Kernel & \texttt{Covariance\allowbreak{}Blocks\allowbreak{}Portfolio\allowbreak{}Reentry.\allowbreak{}is\allowbreak{}Greatest\_\allowbreak{}held\allowbreak{}Set\allowbreak{}Count} \\
Theorem~\ref{thm:family}: Exceptional pair & Lean Kernel & \texttt{Covariance\allowbreak{}Blocks\allowbreak{}Portfolio\allowbreak{}Reentry.\allowbreak{}hidden\allowbreak{}Block\allowbreak{}Cov\_\allowbreak{}reentry} \\
Corollary~\ref{cor:size}: No fixed size suffices & Lean Kernel & \texttt{Covariance\allowbreak{}Blocks\allowbreak{}Portfolio\allowbreak{}Reentry.\allowbreak{}no\_\allowbreak{}bounded\_\allowbreak{}block\_\allowbreak{}test} \\
Proposition~\ref{prop:examples}: Three assets & Lean Kernel & \texttt{Covariance\allowbreak{}Blocks\allowbreak{}Portfolio\allowbreak{}Reentry.\allowbreak{}three\allowbreak{}Asset\_\allowbreak{}reentry} \\
Proposition~\ref{prop:four}: Four assets & Lean Kernel & \texttt{Covariance\allowbreak{}Blocks\allowbreak{}Portfolio\allowbreak{}Reentry.\allowbreak{}four\allowbreak{}Asset\_\allowbreak{}reentry} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Data and use of AI}
The paper's public repository holds the Lean statements and proofs.
The supports of the examples in the original simplex were also
enumerated in exact rational arithmetic by a separate program.
This enumeration checks the examples independently of the change
of parameter. Alone it makes no universal assertion. AI systems
developed and checked the arguments and prepared this manuscript.
No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{firstNumerator}{150}{%
  \ifstrequal{#1}{strictCount}{11}{%
  \ifstrequal{#1}{tieCount}{10}{%
  \textbf{[MISSING VAL: #1]}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{firstNumerator}{one hundred fifty}{%
  \ifstrequal{#1}{strictCount}{eleven}{%
  \ifstrequal{#1}{tieCount}{ten}{%
  \textbf{[MISSING WORD: #1]}}}}%
}